\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Hyperflexes and Unirationality of del Pezzo surfaces of degree two},
  pdfauthor={Alexander Duncan}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P}
\newcommand{\kk}{\bar k}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Pic}{Pic}

\title[Hyperflexes and Unirationality of del Pezzo surfaces of degree two]
  {Hyperflexes and Unirationality of del~Pezzo surfaces of degree two}
\author{Contributor: Alexander Duncan}
\address{Department of Mathematics, University of South Carolina, Columbia, SC 29208, USA}
\email{duncan@math.sc.edu}
\date{\today}

\begin{document}
\begin{abstract}
Let $X$ be a smooth del Pezzo surface of degree two over a field $k$
of characteristic different from $2$ and $3$. We prove that if $X$
is not $k$-unirational and has a $k$-point, then it has exactly one,
two, or four $k$-points.
All lie on the ramification curve of the anticanonical map and are
fixed by a common $k$-involution distinct from the Geiser involution.
In particular, five rational points suffice for unirationality.
The proof uses results of Gao and Shramov and a pencil of conics
tangent to the branch quartic at two points. When the quartic has
a rational hyperflex, we prove unirationality by constructing a
nonconstant rational map to $X$ from a unirational conic bundle.
\end{abstract}
\maketitle

\section{Introduction}

Does a rational point on a del Pezzo surface suffice for
unirationality? The answer is affirmative in degrees at least three
by work of Segre, Manin, and Koll\'ar
\cite{SegreCubicSurfaces,ManinCubicForms,KollarCubic}. In degree two
the question remains open. We show that all the rational points of
a counterexample would lie over one line in the anticanonical plane.

Throughout, $k$ is a field of characteristic different from $2$ and $3$
with algebraic closure $\kk$, and $X$ is a smooth del Pezzo surface
of degree two over $k$. The anticanonical map
$\pi\colon X\to\PP^2$ is a double cover branched along a smooth
plane quartic $B$. We write the double cover as $w^2=F(x,y,z)$
in $\PP(1,1,1,2)$, with $B=(F=0)$. The map $\pi$ identifies
its ramification curve $R$ with $B$.
The deck transformation $\gamma$ is the Geiser involution.
Unirationality and rational points are understood over $k$.

\begin{theorem}\label{thm:main}
Suppose that $X$ is not unirational. Then either $X(k)$ is empty,
or it consists of exactly one, two, or four points, all on $R$ and
all fixed by a common involution $\sigma\in\Aut_k(X)$ distinct from
$\gamma$. In the latter case $\pi(X(k))$ is the set of rational
points of a transverse line section of $B$.
\end{theorem}

\begin{corollary}\label{cor:density}
If $X$ has at least five rational points, then $X$ is unirational.
If $k$ is infinite, the conditions that $X$ be unirational, that
$X(k)$ be Zariski dense, and that $X(k)$ be infinite are equivalent.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main} and note that unirationality implies
density of rational points over an infinite field.
\end{proof}

Over finite fields, $X$ is always unirational
\cite[Theorem~1.1]{SalgadoTestaVarillyAlvarado}. The three cases
left open there, all in characteristic $3$, were settled by Festi
and van Luijk \cite{FestiVanLuijk}.

Refining Manin's construction \cite{ManinCubicForms}, Salgado,
Testa, and V\'arilly-Alvarado proved that a point off $R$ suffices
unless it lies on four geometric exceptional curves
\cite[Corollary~3.3, p.~129]{SalgadoTestaVarillyAlvarado}.
Gao \cite[Corollary~2]{GaoGeneralizedIskovskikh} treated these
\emph{generalized Eckardt points} over infinite fields. Thus
\begin{equation}\label{eq:gao}
               X(k)\setminus R(k)\ne\varnothing
               \quad\Longrightarrow\quad X\text{ is unirational}.
\end{equation}

For points on $R$ the starting point is the following theorem of
Shramov. A \emph{hyperflex} of $B$ is a point where the tangent line
has intersection multiplicity four with $B$.

\begin{theorem}[Shramov {\cite[Theorem~1.3]{ShramovRamification}}]
\label{thm:shramov}
Suppose that $q\in B(k)$ is not a hyperflex and that no involution
of $B_{\kk}$ fixes $q$. Then $X$ is unirational.
\end{theorem}

When the tangent has contact order two, Shramov uses the pencil of conics
having contact of order at least four with $B$ at $q$. Its pullback
gives a genus-one fibration with a rational bisection. After base
change along this bisection, doubling one section with the other as
origin produces a rational curve on $X$ precisely when no geometric
involution fixes $q$ \cite[Lemma~3.1]{ShramovRamification}.

At a hyperflex the quartic and its tangent line agree to order
four at $q$. A conic with contact at least four must therefore
contain that line, by B\'ezout's theorem. We treat this case by a
different construction.

\begin{theorem}\label{thm:hyperflex}
If $B$ has a rational hyperflex, then $X$ is unirational.
\end{theorem}

Theorem~\ref{thm:hyperflex} applies to every quadratic twist of the
double cover. The hyperflex tangent pulls back to two geometric
exceptional curves \cite[Lemma~2.1]{SalgadoTestaVarillyAlvarado},
which may be conjugate. In Section~\ref{sec:hyperflex} we construct
a conic bundle with at most seven singular geometric fibers and a
rational point, together with a nonconstant rational map to $X$.
We use the unirationality theorem of Koll\'ar and Mella
\cite[Corollary~8, p.~919]{KollarMellaConicBundles} for the source, with
a separate construction in one case in characteristic $5$.

It remains to pass from an involution at each rational point to
one involution fixing them all. In Section~\ref{sec:common} we
use conics tangent to $B$ at two prescribed points. Completing a
square on the pullback of the generic conic either produces a
rational curve or exhibits a reflection fixing both points.
Section~\ref{sec:further} gives additional criteria in terms of the
ground field and the bitangents of $B$.

\section{A common involution}\label{sec:common}

The rational curve criterion of Salgado, Testa, and V\'arilly-Alvarado
\cite[Theorem~3.2, p.~128]{SalgadoTestaVarillyAlvarado} says that a
nonconstant $k$-morphism $\PP^1_k\to X$ suffices for unirationality.
We use it in the following form.

\begin{lemma}\label{lem:source}
If there is a nonconstant rational map $V\dashrightarrow X$ from a
unirational variety $V$, then $X$ is unirational.
\end{lemma}
\begin{proof}
For finite $k$ the conclusion holds unconditionally. For infinite
$k$, compose with a dominant rational map from projective space.
By density we can choose two rational points where the composite
is defined and takes distinct values. Restriction to their joining
line gives a nonconstant rational map from $\PP^1_k$ to $X$,
which extends to a morphism by properness.
\end{proof}

\subsection{Involutions of the branch curve}
We recall the geometry of an involution of a smooth plane quartic
\cite{DolgachevCAG,ShramovRamification}.

\begin{lemma}\label{lem:reflection}
A point $q\in B(k)$ is fixed by at most one involution of $B_{\kk}$.
If such an involution exists, it is defined over $k$. It is induced
by a projective reflection whose fixed line meets $B$ transversely
in the four geometric fixed points. It lifts to a non-Geiser
involution of $X$ over $k$.
\end{lemma}
\begin{proof}
The plane embedding of $B$ is canonical, so every automorphism acts
by a projectivity. The stabilizer of $q$ is finite since $B$ has
genus three. We first show that in characteristic $p\ge5$ its order
is prime to $p$. Otherwise it contains an element of order $p$.
Take $q=[1:0:0]$ with tangent $z=0$. The element preserves this
flag, so after scaling its matrix it acts by
\[
        (x,y,z)\longmapsto (x+\alpha y+\beta z,y+\nu z,z).
\]
If $\alpha=0$, the orbit of any point of $B$ off the tangent
consists of $p$ collinear points, contrary to B\'ezout's theorem.
If $\alpha\ne0$, every point of the tangent other than $q$ has
orbit of size $p$. Hence the tangent cuts out $4q$, so
$F=ay^4+zH_3(x,y,z)$ with $H_3(1,0,0)\ne0$ by smoothness.
The substitution preserves $F$ since its multiplier is a $p$th
root of unity. Yet it changes the coefficient of $x^2yz$ by
$3\alpha H_3(1,0,0)$, a contradiction.

The stabilizer therefore acts faithfully on $T_qB$. Indeed, if an
element of order $m>1$ acts by $t\mapsto t+at^n+O(t^{n+1})$ in a
local parameter, with $n>1$ and $a\ne0$, its $m$th iterate has
coefficient $ma\ne0$ at $t^n$. Thus the stabilizer is cyclic.
Its unique involution, if present, is Galois
invariant and hence defined over $k$, since the automorphism scheme
of $B$ is finite \'etale by $H^0(B,T_B)=0$.

The induced projective involution has a fixed line and an isolated
fixed point, both defined over $k$. In suitable coordinates it sends $x$ to $-x$
and fixes $y,z$. It takes $F$ to $F$ or $-F$.
The latter would force $x$ to divide $F$, so
\begin{equation}\label{eq:reflection}
          F=ax^4+x^2 f_2(y,z)+f_4(y,z).
\end{equation}
Smoothness gives $a\ne0$ and forces $f_4$ to have simple roots.
In particular the center $[1:0:0]$ lies off $B$. Keeping $w$ fixed
gives the asserted lift.
\end{proof}

\begin{lemma}\label{lem:tangents}
Suppose that $X$ is not unirational. If $q\in B(k)$ is not a
hyperflex, the tangent at $q$ cuts out $2q+q'+q''$ with $q,q',q''$
distinct over $\kk$. The line joining any two distinct points of
$B(k)$ is transverse to $B$.
\end{lemma}
\begin{proof}
At an ordinary flex the tangent cuts out $3q+q'$. Its inverse image
has genus-zero normalization with a rational point above $q'$, contrary to
Lemma~\ref{lem:source}. If the tangent cuts out $2q+2q'$, the
involution given by Theorem~\ref{thm:shramov} fixes $q$ and preserves
the tangent, hence fixes $q'$ as well. The tangent would then be the
fixed line, contradicting Lemma~\ref{lem:reflection}.

A line through two distinct points of $B(k)$ cannot be a hyperflex
tangent. By the first assertion, if the line is not transverse, its
intersection multiplicities must be $2,1,1$. The inverse image
has normalization a double cover of the line branched at the two
simple intersections. At least one is rational, so again the
normalization is $\PP^1_k$.
\end{proof}

\begin{remark}
The hyperflex restriction applies only to the first assertion.
Theorem~\ref{thm:hyperflex}, proved in Section~\ref{sec:hyperflex},
will show that $B$ has no rational hyperflex when $X$ is not
unirational.
\end{remark}

\subsection{Two points}
\begin{proposition}\label{thm:two-points}
Suppose that $X$ is not unirational. For any two distinct points
$q_1,q_2\in B(k)$ there is an involution of $B$ fixing both.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:tangents} the joining line and the tangents form
a triangle. Take $q_1=[1:0:0]$, $q_2=[0:1:0]$ and the respective
tangents $y=0$, $x=0$. The conics $xy=tz^2$ are tangent to $B$
at both points. On $z=1$, grouping the monomials of $F$ by the
difference of the exponents of $x$ and $y$ gives
\[
 F(x,y,1)=L(t)x^2+M(t)x+N(t)+J(t)y+P(t)y^2,\qquad t=xy.
\]
Indeed the tangent conditions exclude the terms $x^3,y^3$ on this
chart, and
\[
 F(x,y,0)=xy(Ax^2+B_0xy+Cy^2),\qquad AC(B_0^2-4AC)\ne0
\]
by transversality. Thus $L,P$ are linear with leading coefficients
$A,C$, respectively, $M,J$ have degree at most one, and
$N=B_0t^2+O(t)$ at infinity.

On the generic conic put $y=t/x$ and $W=xw$. Its inverse image has
equation
\[
 W^2=Lx^4+Mx^3+Nx^2+tJx+t^2P.
\]
Over the rational function field $k(s)$ with $s^2=L(t)$, complete
the square at infinity. With
\[
         u=\frac{M}{2L},\qquad v=\frac{N}{2L}-\frac{u^2}{2}
\]
the equation becomes
\begin{equation}\label{eq:remainder}
 W^2=L(x^2+ux+v)^2+(tJ-Mv)x+t^2P-Lv^2.
\end{equation}
The constant term of the remainder is nonzero, since
\[
 t^2P-Lv^2=\left(C-\frac{B_0^2}{4A}\right)t^3+O(t^2).
\]
If $tJ-Mv\ne0$, the remainder has a nonzero root $x\in k(t)$.
Taking $W=s(x^2+ux+v)$ gives a $k(s)$-point of $X$ varying with
$t=xy$, contrary to Lemma~\ref{lem:source}.

Consequently $8L^2tJ=4LMN-M^3$. Reducing modulo $L$ gives $L\mid M$,
so $M=\lambda L$ for some $\lambda\in k$. Hence
\[
              tJ=\lambda N/2-\lambda^3 L/8.
\]
If $\lambda\ne0$, evaluation at $t=0$ gives
$F(x,0,1)=L(0)(x+\lambda/2)^2$.
This makes $y=0$ a component of $B$ or a bitangent at two distinct
points, both impossible. Thus $\lambda=0$ and $M=J=0$. Homogenizing,
we see that $F$ is even in $z$. The reflection $z\mapsto-z$ fixes
both points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming
Theorem~\ref{thm:hyperflex}]
Suppose $X$ is not unirational and $X(k)\ne\varnothing$.
By \eqref{eq:gao} all rational points lie on $R$. Fix $q\in B(k)$.
By Theorems~\ref{thm:shramov} and~\ref{thm:hyperflex}, an involution
of $B_{\kk}$ fixes $q$. By Lemma~\ref{lem:reflection} it is unique.
Applying Proposition~\ref{thm:two-points} to $q$ and each other
rational point shows that this same involution fixes all of $B(k)$.
Each of its two lifts fixes all of $X(k)$. The fixed line in the plane
cuts out four distinct geometric points of $B$. If three are rational,
the fourth is rational as well.
\end{proof}

\section{A rational hyperflex}\label{sec:hyperflex}

We prove Theorem~\ref{thm:hyperflex}. The construction has two
parts. We choose a center for a Taylor expansion of the branch
polynomial, subject to one equation on its first and second
derivatives. The possible choices form a conic bundle. A quadratic
norm identity then gives a point of the double cover over the
function field of this bundle.

\subsection{Conic bundles}
By Koll\'ar and Mella \cite[Corollary~8, p.~919]{KollarMellaConicBundles},
a conic bundle over $\PP^1_k$ with at most seven singular geometric
fibers is unirational if it has a $k$-point. In both applications
below our point is the node of a singular fiber.

\begin{lemma}\label{lem:bundle}
Let $V$ be a surface birational to a conic bundle over $\PP^1_k$
with smooth generic fiber. Suppose it has a smooth conic model away
from a finite set of closed points of the base with separable
residue fields and total degree at most seven. If at one rational
point of this set the determinant of the symmetric matrix defining
a local plane model has a simple zero, then $V$ is unirational.
\end{lemma}
\begin{proof}
Write $C=\PP^1_k$, let $K=k(C)$ be its function field, and denote
the finite set in the statement by $S$. Let $P_0\in S$ be the
rational point where the determinant has a simple zero. We keep
the given smooth conic model over $C\setminus S$ and construct a
model near each $P\in S$.

For a closed point $P\in S$, let $R_P=\mathcal O_{C,P}$ be the
local ring of the base at $P$ and $k(P)$ its residue field.
Choose a uniformizer $t_P$, that is, a generator of the maximal
ideal of $R_P$. For $a\in K^\times$,
write $v_P(a)$ for the order of vanishing of $a$ at $P$. Thus
$a=t_P^{v_P(a)}u$ for a unit $u\in R_P^\times$, and $v_P(a)$ is
negative if $a$ has a pole at $P$.

At $P_0$ use the given plane model. Its symmetric matrix $M$ has
entries in $R_{P_0}$ and $v_{P_0}(\det M)=1$. Its reduction has
rank two, since rank at most one would make the determinant
divisible by $t_{P_0}^2$. Completing squares over $R_{P_0}$ splits
off two unit coefficients. The third coefficient then has order
of vanishing one at $P_0$ because the determinant does.
Thus the equation at $P=P_0$ has the form
\begin{equation}\label{eq:local-conic}
        u_1 X_1^2+u_2 X_2^2+t_P u_3 X_3^2=0,
        \qquad u_i\in R_P^\times.
\end{equation}

Now fix $P\in S\setminus\{P_0\}$. Diagonalize the generic conic
over $K$, writing its equation as $\sum_{i=1}^3 a_i X_i^2=0$.
For each $i$ write $v_P(a_i)=2n_i+\epsilon_i$ with $n_i\in\mathbb Z$
and $\epsilon_i\in\{0,1\}$. Then $a_i=t_P^{2n_i+\epsilon_i}u_i$
for some $u_i\in R_P^\times$.
Substituting $X_i=t_P^{-n_i}Y_i$ gives coefficients
$t_P^{\epsilon_i}u_i$. If at least two $\epsilon_i$ equal one,
multiply the equation by $t_P$ and substitute
$Y_i=t_P^{-\epsilon_i}Z_i$. The new coefficients are
$t_P^{1-\epsilon_i}u_i$. Thus either all three coefficients are
units, giving a smooth conic over $R_P$, or after permuting the
variables we obtain \eqref{eq:local-conic}.

In \eqref{eq:local-conic} the only singular point of the fiber
over $P$ is $[0:0:1]$. Since the residue field of $P$ is separable
over $k$, $t_P$ remains a local parameter at every geometric point
of $C$ above $P$. On the chart $X_3=1$ the linear term of the
equation at the node is $u_3(P)t_P$, so the total space is smooth
there. In particular the node over $P_0$ gives a $k$-point.

Each local equation extends to an open neighborhood $U_P$ of $P$
meeting $S$ only at $P$. After shrinking $U_P$, the isomorphism
of generic conics extends over $U_P\setminus\{P\}$, so we can glue
these models to the given one over $C\setminus S$. The resulting
smooth surface is birational to $V$ and projective over $C$ by
the relative anticanonical bundle. It has at most
$\sum_{P\in S}[k(P):k]\le7$ singular geometric fibers.
Contracting one component of each split singular fiber over its
residue field gives a minimal conic bundle
\cite[pp.~918, 920]{KollarMellaConicBundles}. The image of the
node over $P_0$ is still a $k$-point, so Koll\'ar and Mella's
criterion gives unirationality.
\end{proof}

\subsection{Normal form and the auxiliary surface}
Put the hyperflex at $[0:1:0]$ in coordinates $[T:z:v]$ and its
tangent at $v=0$. The restriction of the branch form to $v=0$
is $B_0T^4$ with $B_0\ne0$. Smoothness forces the coefficient
$A_0$ of $vz^3$ to be nonzero. On $v=1$ translate $z$ by an affine
linear function of $T$ to remove the quadratic term in $z$, then
translate $T$ to remove the pure cubic term in $T$. This gives
\[
 y^2=A_0z^3+B_0T^4+(a_2T^2+a_1T+a_0)z+p_0T^2+q_0T+s_0.
\]
Take $\delta^2=B_0$ and $\lambda=4/(A_0B_0)$. Over $k(\delta)$ put
\[
       x=\lambda z,\qquad \tau=\delta\lambda T,\qquad
       w=\delta\lambda^2y.
\]
The equation takes the form
\begin{equation}\label{eq:normal}
 w^2=G(x,\tau)=4x^3+\tau^4-2jx\tau^2-4bx\tau+cx+p\tau^2+q\tau+s,
\end{equation}
where $j,c,p,s\in k$, $b=\delta b_0$ with $b_0\in k$, and
$q\in\delta k$. Under the change of sign of $\delta$, the coordinates
$\tau,w$ change sign and $x$ is unchanged.

For a parameter $r$ put
\[
 J=r\left(\frac j3-\frac r2\right),\qquad
 A(r)=\frac{r^4}{4}-\frac{jr^3}{2}+\frac{j^2r^2}{3}-pr-c.
\]
We expand $G$ at $(J,u)$, where $u=\delta v_1$. We evaluate all
partial derivatives of $G$ at this center. Choose
$v_1$ and an auxiliary variable $\ell$ subject to
\begin{equation}\label{eq:center}
 G_x+\frac r2G_{\tau\tau}=9J^2+r^3(r-j/2)-12r\ell^2.
\end{equation}
This relation between the coefficients of $a$ and $t^2$ in
$G(J+a,u+t)$ will allow us to complete a square in
\eqref{eq:expanded}. By \eqref{eq:normal}, the equation is
\begin{equation}\label{eq:bundle}
       12r\ell^2+(6r-2j)B_0v_1^2-4B_0b_0v_1=A(r).
\end{equation}

Let $V$ denote the unique component of \eqref{eq:bundle} dominating
the $r$-line.

\begin{lemma}\label{lem:unirat}
The surface $V$ is unirational.
\end{lemma}
\begin{proof}
The determinant of the homogenized conic in \eqref{eq:bundle} is
\[
       -12rB_0\big((6r-2j)A(r)+4B_0b_0^2\big),
\]
a polynomial of degree six. At infinity put $z'=1/r$,
$U_1=(z')^2\ell$ and $V_1=(z')^2v_1$. Multiplying by $(z')^5$ gives
\[
 12U_1^2+(6-2jz')B_0V_1^2-4B_0b_0(z')^3V_1=(z')^5A(1/z').
\]
The right side begins with $z'/4$. Thus the origin is a rational
point smooth on the total space, and the determinant has a simple
zero there.

Lemma~\ref{lem:bundle} applies unless the quintic
$(6r-2j)A(r)+4B_0b_0^2$ has an inseparable irreducible factor.
This requires characteristic $5$, and then the quintic is a
polynomial in $r^5$. Its coefficient of $r^4$ is $-7j/2$, so
$j=0$. The coefficients of $r^2$ and $r$ are now $-6p$ and $-6c$,
so $p=c=0$. In this case the base change $r=48T^2$ gives a point
on the generic conic \eqref{eq:bundle} with
$v_1=0$ and $\ell=48T^3$. The resulting surface is rational and
dominates $V$.
\end{proof}

\subsection{The Taylor expansion}
Work over $k(\delta)(V)$. Define $m,E,g,L$ successively by the
following equations.
\begin{equation}\label{eq:taylor}
\begin{aligned}
 -G_{x\tau}/4 &=3ru+2m,\\
 G_{\tau\tau}/2 &=r^2(r-j/2)+4\ell^2+4mE,\\
 G_{\tau} &=r^2(5r-2j)u+2r^2m+16g\ell m,\\
 G(J,u)&=4r^3u^2+8r^2um+16g^2m^2-6JrmE-8r\ell mL.
\end{aligned}
\end{equation}
Each equation is linear in the new unknown. The generic conic is
smooth, so neither $\ell$ nor $m=(b-(3r-j)u)/2$ vanishes identically.
Equation~\eqref{eq:center} gives the remaining first derivative.
\begin{equation}\label{eq:fx}
               G_x=9J^2-16r\ell^2-4rmE.
\end{equation}

We seek a point with $x=J+a$ and $\tau=u+t$. To organize the
Taylor expansion, put
\begin{equation}\label{eq:aux}
\begin{aligned}
 D&=t^2-ra-\tfrac32 Jr, & C&=D-2ra+\tfrac12r^3,\\
 U&=2r^3u+tC, & \eta&=t^2-4ra.
\end{aligned}
\end{equation}
These expressions isolate a square $U^2$ and a product of two
quadratic forms in the terms independent of $m$. We claim that
\begin{equation}\label{eq:expanded}
\begin{aligned}
 r^3G(J+a,u+t)
    &=U^2-\eta(D^2-4r^3\ell^2)\\
    &\quad+4mr^2\big(U-(t-rE)D+4rgt\ell-2r^2\ell L\big)\\
    &\quad+16r^3g^2m^2.
\end{aligned}
\end{equation}
To verify this, start with the Taylor expansion
\begin{align*}
 G(J+a,u+t)
  &=G(J,u)+aG_x+tG_\tau+12Ja^2+atG_{x\tau}
       +\tfrac12 t^2G_{\tau\tau}\\
  &\quad+4a^3-2jat^2+4ut^3+t^4.
\end{align*}
After substitution from \eqref{eq:taylor} and \eqref{eq:fx} the
coefficient of $m$ in this expansion is
\[
 4ED+8r^2u+2t(r^2-4a)+16gt\ell-8r\ell L.
\]
This gives the linear term in \eqref{eq:expanded} since
$C-D=r(r^2/2-2a)$. The quadratic term comes from $G(J,u)$ alone.
The terms independent of $m$, before multiplication by $r^3$, are
\[
 4r^3u^2+4utC+4\ell^2\eta
     +a(2a+3J)^2+t^2\big(t^2-2ja+r^2(r-j/2)\big).
\]
For the last two terms use
\[
 t^2C^2-\eta D^2
   =r^3\big[a(2a+3J)^2+t^2\big(t^2-2ja+r^2(r-j/2)\big)\big].
\]
Indeed, writing $d=a+3J/2$ and $f=r^2/2-2a$, the left side is
\[
 r(2f+4a)t^4+r^2(f^2-2fd-8ad)t^2+4r^3ad^2,
\]
where $2f+4a=r^2$ and
\[
 f^2-2fd-8ad=r^2(r^2/4-3J/2)-a(3r^2+6J).
\]
Our choice of $J$ gives $3r^2+6J=2jr$ and
$r^2/4-3J/2=r(r-j/2)$. This proves \eqref{eq:expanded}.

\subsection{The norm identity}
We seek a line in the $(a,t)$-plane on which $\eta$ and
$D^2-4r^3\ell^2$ are both norms for the extension obtained by
adjoining $\sqrt{r^3}$. Determine $e,h$ by the linear equations
\begin{equation}\label{eq:eh}
             E=e+2gh,\qquad L=2ge+rh.
\end{equation}
The pole calculation below shows that $r-4g^2\ne0$.
Taking $P=t-re$, we solve $t^2-4ra=P^2-r^3h^2$ for $a$ to obtain
the required line
\begin{equation}\label{eq:line}
 a=\frac{et}{2}-\frac{re^2}{4}+\frac{r^2h^2}{4},\qquad
 \eta=P^2-r^3h^2.
\end{equation}
Multiplying the two norms in \eqref{eq:expanded} gives
\[
   \eta(D^2-4r^3\ell^2)=V_0^2-r^3W^2,\qquad
   V_0=PD+2r^3h\ell,\quad W=hD+2P\ell.
\]
By \eqref{eq:eh}, the expression multiplying $4mr^2$ in
\eqref{eq:expanded} simplifies to
\[
       U-(t-rE)D+4rgt\ell-2r^2\ell L=U-V_0+2rgW.
\]
Consequently
\begin{equation}\label{eq:factor}
 r^3\big(G(J+a,u+t)-(W+4gm)^2\big)
                  =(U-V_0)(U+V_0+4mr^2).
\end{equation}
The first factor is linear in $t$. Indeed,
$U-V_0=2r^3(u-h\ell)+t(C-D)+reD$, so \eqref{eq:line} gives
\begin{equation}\label{eq:linear}
 \frac{4(U-V_0)}{r^3}
 =2(1-h^2)t+e(e^2+3r-2j-rh^2)+8(u-h\ell).
\end{equation}
By Lemma~\ref{lem:pole} below, $1-h^2\ne0$. Choose $t$ to make
\eqref{eq:linear} vanish. The factorization \eqref{eq:factor} then
gives the point
\begin{equation}\label{eq:point}
             (x,\tau,w)=(J+a,u+t,W+4gm).
\end{equation}

\subsection{Nonconstancy and descent}
It remains to justify the divisions and show that the resulting
point varies for every smooth branch quartic. We do this at a single
place of the generic conic.

\begin{lemma}\label{lem:pole}
On the generic conic over $\kk(r)$ the divisor $\ell=0$ is a closed
point of degree two. The functions $r-4g^2$ and $1-h^2$ are nonzero,
and at this point either $\tau$ has a pole of order four or $x$ has
a double pole.
\end{lemma}
\begin{proof}
At $\ell=0$ the coordinate $u$ satisfies
\[
             (6r-2j)u^2-4bu=A(r).
\]
The discriminant has degree five in $r$, so the quadratic is
irreducible over $\kk(r)$. Thus $\ell$ is a uniformizer and $m$ is
a unit, since its vanishing would give $u\in\kk(r)$. The second
equation of \eqref{eq:taylor} shows that $E$ is regular.

Suppose first that
$G_\tau-r^2(5r-2j)u-2r^2m$ has nonzero residue.
Then $g$ has a simple pole by the third equation of \eqref{eq:taylor}.
In the last equation the term $16g^2m^2$ has a double pole, so
$L$ has a triple pole. It follows that
\[
             h=\frac{L-2gE}{r-4g^2},\qquad e=E-2gh
\]
have poles of orders one and two. In particular both $r-4g^2$
and $1-h^2$ are nonzero. In the constant term of \eqref{eq:linear}
only $e^3$ has a pole of order six, whereas the coefficient of
$t$ has a pole of order two. Thus $t$, and hence $\tau=u+t$,
has a pole of order four.

Suppose now that the residue vanishes. Set $d=6r-2j$.
Since $G_\tau=4u^3-4jJu-4bJ+2pu+q$, reducing by
$u^2=(A(r)+4bu)/d$ gives the coefficient of $u$ in the basis
$1,u$ as
\[
 H=\frac{4A(r)}{d}+\frac{64b^2}{d^2}-4jJ+2p-r^2(2r-j).
\]
Since $H=0$, the coefficient of $d^{-2}$ forces $b=0$. Now
$dH=-11r^4+20jr^3+O(r^2)$ at infinity, so the characteristic is
$11$ and $j=0$. This leaves $dH=8pr-4c$, whence $p=c=0$.
The constant coefficient of the residue is then $q$, so $q=0$.

Thus $G=4x^3+\tau^4+s$. In characteristic $11$,
\eqref{eq:bundle} gives $u^2=r^3/2-2\ell^2$. By \eqref{eq:taylor},
\[
 m=-3ru/2,\qquad 16g\ell m=4u^3-2r^3u=-8\ell^2u.
\]
Hence $g=\ell/(3r)$. Reducing the second and fourth equations
of \eqref{eq:taylor} modulo $\ell$ gives
\[
 mE\equiv r^3/2,\qquad 8r\ell mL\equiv r^6/2-s\pmod{\ell}.
\]
Hence $r-4g^2$ is a unit and $L$ has a simple pole. By
\eqref{eq:eh}, $h$ has a simple pole and $e$ is regular.
In \eqref{eq:linear} the coefficient of $t$ has a double pole
and the constant term has pole order at most two. Thus $t$ is
regular. By \eqref{eq:line}, $x=J+a$ has a double pole coming
from $r^2h^2/4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hyperflex}]
If $\delta\notin k$, conjugation sends $u,b,q$ to their negatives.
By \eqref{eq:taylor} and \eqref{eq:eh} it fixes $g$ and negates
$m,E,L,e,h$. By \eqref{eq:linear} and \eqref{eq:line} it negates
$t$ and fixes $a$. Hence it fixes $x$ and negates $\tau,w$ in
\eqref{eq:point}. The original coordinates $z,T,y$ belong to $k(V)$
in both the split and nonsplit cases. The resulting map
$V\dashrightarrow X$ is nonconstant by Lemma~\ref{lem:pole}.
Apply Lemmas~\ref{lem:unirat} and~\ref{lem:source}.
\end{proof}

\begin{remark}\label{rem:inner-galois}
Theorem~\ref{thm:hyperflex} applies, in particular, to a rational
\emph{inner Galois point} $q$ of $B$, where projection from $q$
gives a degree-three cover that is Galois over $\kk$. Indeed,
a generator of the deck group extends to the canonical plane
and preserves each line through $q$, hence fixes $q$. Thus the
projection is totally ramified at $q$. Its fiber there is cut out
by the tangent after subtracting $q$, so the tangent cuts out $4q$.
\end{remark}

\section{Further consequences}\label{sec:further}

\subsection{The ground field}
\begin{corollary}\label{cor:br2}
If $\Br(k)[2]=0$ and $X$ has a rational point, then $X$ is
unirational.
\end{corollary}
\begin{proof}
Suppose otherwise, and choose $q\in B(k)$ by Theorem~\ref{thm:main}.
The inverse image of the tangent at $q$ is the \emph{spine} at the
point over $q$ \cite[Definition~2.6]{SalgadoTestaVarillyAlvarado}.
By Theorem~\ref{thm:hyperflex}, $q$ is not a hyperflex. Thus
Lemma~\ref{lem:tangents} gives two further simple intersections
of the tangent with $B$. The normalization of the spine is a
smooth genus-zero curve. Its class
in $\Br(k)[2]$ vanishes, so it is isomorphic to $\PP^1_k$.
Apply Lemma~\ref{lem:source}.
\end{proof}

For the broader question of rational points on rationally connected
varieties over $C_1$ fields, see Pieropan \cite{PieropanC1}.
In degree two there is a direct argument.

\begin{corollary}\label{cor:C1}
If $k$ is a $C_1$ field, then $X$ is unirational.
\end{corollary}
\begin{proof}
Every conic over $k$ has a rational point, so the preceding proof
only requires a point of $X$. Write $X$ as $w^2=F(x,y,z)$. If
every element of $k$ is a square this is immediate. Otherwise
choose a nonsquare $d\in k^\times$. The quartic
\[
                   (u^2-dv^2)^2=F(x,y,z)
\]
in five variables has a nontrivial zero over $k$. At such a zero
$x,y,z$ cannot all vanish, so $w=u^2-dv^2$ gives the required point.
\end{proof}

\subsection{Rational points and the Picard group}
If $X(k)\ne\varnothing$ and $X$ is not unirational, then
$\operatorname{rk}\Pic(X)=1$. Indeed, the geometric exceptional curves
are defined over a separable closure of $k$, since their normal
bundles $\mathcal O_{\PP^1}(-1)$ make them isolated reduced points
of the Hilbert scheme. A Galois orbit of pairwise disjoint exceptional
curves could be contracted over $k$, giving a del Pezzo surface of
higher degree with a rational point. Such a surface is unirational
\cite{ManinCubicForms,KollarCubic}.

Thus $X$ remains minimal over the perfect closure of $k$, which
has the same absolute Galois group. If the Picard rank exceeds one,
the classification of minimal geometrically rational surfaces
\cite{IskovskikhFactorization} gives a conic bundle over that field.
It has $8-K_X^2=6$ singular geometric fibers, each a pair of
exceptional curves. Hence the fiber class is defined over a separable
closure of $k$ and is Galois invariant. Since $X(k)\ne\varnothing$,
the class descends to $\Pic(X)$, and its complete pencil gives a
conic bundle over $\PP^1_k$. This contradicts Koll\'ar and Mella
\cite[Corollary~8, p.~919]{KollarMellaConicBundles}.

If $k$ is infinite and $X$ has at least five rational points,
Corollary~\ref{cor:density} supplies a point off $R$ and off all
exceptional curves. By Demeio, Streeter, and Winter
\cite{DemeioStreeterWinterDP2}, $X$ then has the Hilbert property
if $k$ is Hilbertian of characteristic zero, and satisfies weak
weak approximation if $k$ is a number field.

\subsection{Invariant bitangents}
An involution as in Theorem~\ref{thm:main} imposes an additional
arithmetic restriction. We count a hyperflex tangent as a bitangent.

\begin{theorem}\label{thm:conic-source}
Let $\iota$ be an involution of $B$ fixing $q\in B(k)$. If two
of the four $\iota$-invariant bitangents form a Galois-stable pair,
then $X$ is unirational.
\end{theorem}

\begin{proof}
Use the coordinates of \eqref{eq:reflection} with $q=[0:0:1]$.
The fixed line is transverse, and the other invariant lines are
the lines through $[1:0:0]$. Put $h=f_2/(2a)$. As in
\cite[Example~2.4]{SalgadoTestaVarillyAlvarado}, the restriction of
$F/a$ to such a line is a square over $\kk$ exactly when
$h^2-f_4/a$ vanishes in the corresponding direction $[y:z]$.
A multiple root would give a singularity at $x^2=-h(y,z)$.

The pair and its complement give a factorization
$h^2-f_4/a=A_1A_2$ into binary quadratics over $k$. Interchange
them if necessary and rescale inversely so that $A_2(0,1)=1$.
Then $A_1(0,1)=h(0,1)^2$. With $d=1/a$ we have
\[
          X\colon\quad dw^2=(x^2+h)^2-A_1A_2.
\]
Write $S$ for the surface given by the same equation with $d$
replaced by $1$. On $S$, substituting $w=x^2+h+uA_1$ and canceling
$A_1$ gives the conic
\[
  2ux^2+u^2A_1+2uh+A_2
  =2ux^2+b(u)y^2+2e(u)yz+\rho(u)^2z^2=0,
\]
where $\rho(u)=1+uh(0,1)$. Put $D=b\rho^2-e^2$.
Then $\deg D\le4$ and $D(0)\ne0$ since $A_2$ has distinct roots.

Complete the square in $z$ and twist the resulting square by $d$.
This gives a surface $Y$ with generic conic
\[
              2uU^2+D(u)V^2+dZ^2=0.
\]
The possible bad fibers lie over $0$, the roots of $D$, and
infinity. All these points are separable since $\deg D\le4$.
At $0$ the determinant has a simple zero, so
Lemma~\ref{lem:bundle} shows that $Y$ is unirational.

To construct a map to $X$, work over $k(Y)(\sqrt d)$ and set
\[
      x=U/\rho,\qquad y=V,\qquad
      z_\pm=(\pm\sqrt d\,Z-eV)/\rho^2.
\]
These give distinct points $P_+,P_-$ of $S$ with $w$ as above,
on the same member of the pencil of inverse images of lines through $q$. The ratio
$x/y$ varies on the generic conic, so the inverse image of this
line is a smooth genus-one curve. Take the point over $q$ as
origin. The Geiser involution acts by inversion, since the
degree-two map to the line is ramified at the origin \cite{SilvermanAEC}.

The difference $P_+-P_-$ gives a point on the corresponding curve
on $X$ over $k(Y)$. Indeed, if $d$ is nonsquare, conjugation
exchanges $P_+$ and $P_-$ and hence acts by inversion on their
difference, exactly the descent condition under $w\mapsto\sqrt d\,w$
from $X$ to $S$. For square $d$ this is already a $k$-isomorphism.
The difference is not the origin, so its image determines the line
through $q$ and recovers the nonconstant ratio $x/y$. Thus
$Y\dashrightarrow X$ is nonconstant, and Lemma~\ref{lem:source}
applies.
\end{proof}

In particular, if $X(k)\ne\varnothing$ and $X$ is not unirational,
the Galois action on the four bitangents invariant under the common
reflection has an orbit of size three or four.

\section*{Acknowledgements}
The contributor acknowledges subscription grants from
Anthropic (Academic Teams) and OpenAI (Academic Researchers).

\section*{AI Disclosure}
The contributor used Claude (Anthropic) and Codex (OpenAI) extensively while
researching and writing this document.  The contributor believes that
the main result would not have been found without his involvement,
with many intermediate results being his idea.
However, the main result applying to all hyperflexes made previous ideas
obsolete and was only obtained very recently by Astra~6.3.
It is unclear how much the intermediate results contributed to the
current proof.

\bibliographystyle{alpha}
\bibliography{references}

\begin{thebibliography}{STVA14}

\bibitem[Dol12]{DolgachevCAG}
Igor~V. Dolgachev.
\newblock {\em Classical algebraic geometry: a modern view}.
\newblock Cambridge University Press, Cambridge, 2012.

\bibitem[DSW24]{DemeioStreeterWinterDP2}
Julian~Lawrence Demeio, Sam Streeter, and Rosa Winter.
\newblock Weak weak approximation and the {H}ilbert property for degree-two del {P}ezzo surfaces, 2024.
\newblock arXiv:2303.09299v3.

\bibitem[FvL16]{FestiVanLuijk}
Dino Festi and Ronald van Luijk.
\newblock Unirationality of del {P}ezzo surfaces of degree 2 over finite fields.
\newblock {\em Bull. Lond. Math. Soc.}, 48(1):135--140, 2016.
\newblock arXiv:1505.01145.

\bibitem[Gao26]{GaoGeneralizedIskovskikh}
Runxuan Gao.
\newblock Generalized {Iskovskikh} surfaces and unirationality of del {Pezzo} surfaces of degree 2, 2026.
\newblock arXiv:2610.39284v2.

\bibitem[Isk96]{IskovskikhFactorization}
V.~A. Iskovskikh.
\newblock Factorization of birational mappings of rational surfaces from the point of view of {M}ori theory.
\newblock {\em Russian Math. Surveys}, 51(4):585--652, 1996.

\bibitem[KM17]{KollarMellaConicBundles}
J{\'a}nos Koll{\'a}r and Massimiliano Mella.
\newblock Quadratic families of elliptic curves and unirationality of degree 1 conic bundles.
\newblock {\em Amer. J. Math.}, 139(4):915--936, 2017.
\newblock arXiv:1412.3673v2.

\bibitem[Kol02]{KollarCubic}
J\'anos Koll\'ar.
\newblock Unirationality of cubic hypersurfaces.
\newblock {\em J. Inst. Math. Jussieu}, 1(3):467--476, 2002.

\bibitem[Man86]{ManinCubicForms}
Yu.~I. Manin.
\newblock {\em Cubic forms: algebra, geometry, arithmetic}, volume~4 of {\em North-Holland Mathematical Library}.
\newblock North-Holland Publishing Co., Amsterdam, second edition, 1986.

\bibitem[Pie21]{PieropanC1}
Marta Pieropan.
\newblock On rationally connected varieties over {$C_1$} fields of characteristic {$0$}, 2021.
\newblock arXiv:1905.02227v2.

\bibitem[Seg51]{SegreCubicSurfaces}
Beniamino Segre.
\newblock On the rational solutions of homogeneous cubic equations in four variables.
\newblock {\em Math. Notae}, 11:1--68, 1951.

\bibitem[Shr26]{ShramovRamification}
Constantin Shramov.
\newblock Unirationality of del {P}ezzo surfaces of degree 2 from ramification points, 2026.
\newblock arXiv:2612.27100v1.

\bibitem[Sil09]{SilvermanAEC}
Joseph~H. Silverman.
\newblock {\em The arithmetic of elliptic curves}, volume 106 of {\em Graduate Texts in Mathematics}.
\newblock Springer, Dordrecht, second edition, 2009.

\bibitem[STVA14]{SalgadoTestaVarillyAlvarado}
Cec{\'\i}lia Salgado, Damiano Testa, and Anthony V{\'a}rilly-Alvarado.
\newblock On the unirationality of del {P}ezzo surfaces of degree 2.
\newblock {\em J. Lond. Math. Soc. (2)}, 90(1):121--139, 2014.
\newblock arXiv:1304.6798.

\end{thebibliography}
\end{document}